\documentclass[11pt]{article}
\usepackage[a4paper,margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}{Lemma}
\DeclareMathOperator{\supp}{supp}
\title{A short-word dichotomy conjecture for Cayley diameters}
\author{Niqi Ao\\[-2pt]\small University of Melbourne}
\date{31 December 2026}
\begin{document}
\maketitle
\vspace{-1.2em}
\begin{abstract}
We formulate an asymptotic dichotomy for arbitrary generating sets of alternating and symmetric groups: a near-quadratic word ball should either have nearly linear logarithmic volume or contain a nonidentity permutation with small support. The assertion is a conjecture, not an established diameter bound.
\end{abstract}
Let $G\in\{A_n,S_n\}$, let $S=S^{-1}$ generate $G$, and write
$B_r=\{g\in G:\ell_S(g)\le r\}$, where $\ell_S$ is word length.
Set $h_r=\log|B_r|$ (natural logarithm) and $\gamma=1/3+10^{-6}$.
\begin{conjecture}[Near-quadratic dichotomy]
For every $\varepsilon>0$, uniformly over all such $S$ and all sufficiently large $n$, with $R=\lfloor n^{2+\varepsilon}\rfloor$,
\[
\boxed{\quad h_R\ge n^{1-\varepsilon}
\quad\text{or}\quad
\exists\,1\ne g\in B_R:\ |\supp(g)|\le\gamma n.\quad}
\]
\end{conjecture}
The proposed dichotomy is motivated by conditional entropy and support
methods for low polynomial diameter exponents \cite{ao}, and by recent
uniform polynomial diameter bounds \cite{bhk,eberhard}. Its purpose is to
isolate a concrete short-word problem. A near-cubic diameter conclusion
would additionally require applicable, fully justified estimates for
both alternatives. Neither the conjecture nor an unconditional exponent
three is claimed here.

One elementary observation distinguishes true short-word growth from
abstract subgroup generation (compare the short-conjugate chain count in \cite{eberhard}). Given $1\ne f\in B_L$, let
$K_j=\langle vfv^{-1}:v\in B_j\rangle$.
\begin{lemma}
If $K_0<K_1<\cdots<K_q$, then
$h_{qL+q(q+1)}\ge q\log 2$.
\end{lemma}
\begin{proof}
Choose $c_j=v_jfv_j^{-1}\notin K_{j-1}$ with $v_j\in B_j$.
The products $c_q^{e_q}\cdots c_1^{e_1}$, $e_j\in\{0,1\}$, are
distinct: cancellation at the largest differing index would otherwise
give $c_j\in K_{j-1}$. Each product has length at most
$\sum_{j=1}^q(L+2j)=qL+q(q+1)$.
\end{proof}
Rapid stabilization of $K_j$ does not by itself establish a lower bound
on the size of a short word ball. The remaining challenge is to turn
rapid generation into actual short-word growth or small support, including
the case in which $K_1$ already contains $A_n$.

\small
\noindent\textit{Provenance.} ChatGPT assisted substantially in formulating,
checking and writing this note. The conjecture remains open in this note.

\end{document}